\documentclass[11pt,letterpaper]{article}
\usepackage[margin=0.88in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}
\usepackage{microtype}
\newcommand{\src}[1]{\href{https://github.com/gpartin/LeanGreenIdentitiesDerivation/blob/3b3881b3649b217ec5f50583f0f8c5e85baa6932/LeanGreenIdentitiesDerivation/#1.lean}{\texttt{#1.lean}}}
\title{Finite Green identities, weighted Gauss balance, and grounded response from a reciprocal two-field action}
\author{Greg D. Partin\\Emergent Physics Lab}
\date{Version 1.1, January 2027}
\hypersetup{pdftitle={Finite Green identities, weighted Gauss balance, and grounded response from a reciprocal two-field action},pdfauthor={Greg D. Partin},pdfsubject={Lean 4 formalization of finite mathematical identities},pdfkeywords={Green identities, discrete Gauss balance, weighted lattice, Dirichlet energy, reciprocity, formal verification}}
\begin{document}
\maketitle
\begin{abstract}
For the stationary real regulator tangent of a fixed reciprocal two-field lattice action, we formalize finite weighted Green identities and source-versus-cut balance. Native reverse-bond symmetry yields a self-adjoint spring pairing and an exact mixed-gradient energy expression. A region's spring-source sum equals its two-sided crossing-bond term, and a regional Green second identity retains the antisymmetric boundary flux. Using the previously proved finite Dirichlet solution with boundary reachability, we obtain grounded source reciprocity, a symmetric nonpositive point Green response, exact finite-source representation and a negative-semidefinite source-work form. A harmonic profile minimizes the native directed-bond energy among profiles with its fixed boundary values. The finite cut identity specializes the independently formalized oriented-network divergence theorem of S\'ebastien Sergenton. These Lean 4 checked statements concern a specified stationary linear real tangent, not physical electric charge, Maxwell's or Einstein's equations, nonlinear dynamics, or an infinite-volume continuum Green function.
\end{abstract}
\section{Starting action and finite reversible geometry}
The canonical V3.7 reciprocal action is imported from the pinned C19Core source \cite{core}. Its two complex fields are $\Psi$ and $\chi$. The present work uses the prepared collinear real regulator tangent about the uniform mathematical reference $(\Psi,\chi)=(0,19)$; the separate Laplace project proves the exact action response and stationary tangent bridge \cite{laplace}. In that setting the regulator force of a small real probe has a linear spring term and a higher-order local correction. We use only the resulting stationary linear operator, not the arbitrary finite-amplitude nonlinear force. This reference is a mathematical hypothesis, not an assertion about physical space.

Let $X$ be a finite site type equipped with the native C19 neighbor maps and their reverse maps. Six face directions carry weight 2, twelve edge directions carry weight 1, and the center is the nineteenth site. Thus $\sum_n w_n=24$, every weight is positive, reversal preserves weight, and the directed bond map has an inverse permutation. For real profiles $v:X\to\mathbb R$, the exact action-derived spring is
\begin{equation}
 (Sv)_i=2\sum_n w_n(v_{i+n}-v_i).
 \label{eq:spring}
\end{equation}
The coefficients and factor 2 are native; none is fitted to a measurement. Closed finite periodic cubic geometries are instances, not a continuum field. The grounded results below additionally require nonempty sites and reachability to the prescribed boundary.
\newpage
\section{Closed finite Green identities}
Define the real spring pairing, mixed directed-bond energy and its diagonal by
\begin{align}
 P(u,v)&=\sum_{i\in X}u_i(Sv)_i,\label{eq:pairing}\\
 E(u,v)&=\sum_n w_n\sum_{i\in X}(u_{i+n}-u_i)(v_{i+n}-v_i),\\
 E(u)&=E(u,u)\ge0.
\end{align}
The previous Helmholtz formalization proves the quadratic bond-energy identity $P(u,u)=-E(u)$ on the complete finite lattice \cite{helmholtz}. The new bilinear result uses the actual reverse-edge permutation. Specifically, let $e$ denote a directed native bond with endpoints $s(e),t(e)$ and weight $w_e$. For the weighted transfer $T(u,v)=\sum_e w_eu_{s(e)}v_{t(e)}$, reversal exchanges the two profiles and preserves the sum; hence $T(u,v)=T(v,u)$. Expanding the spring with its exact factor 2 yields
\[
 P(u,v)=2T(u,v)-2\Bigl(\sum_n w_n\Bigr)\sum_i u_iv_i.
\]
Both terms are symmetric, so $P(u,v)=P(v,u)$. The owner theorem \texttt{spring\_\allowbreak{}pairing\_\allowbreak{}symmetric} in \src{Bilinear} establishes this without assuming symmetry of an independently inserted continuum operator. Polarization of the imported quadratic identity then gives the exact closed Green first and second identities
\begin{align}
 \boxed{P(u,v)=-E(u,v)},\label{eq:first}\\
 \boxed{\sum_i\bigl[u_i(Sv)_i-v_i(Su)_i\bigr]=0}.
 \label{eq:second}
\end{align}
See \texttt{green\_\allowbreak{}first\_\allowbreak{}closed} (\src{GreenFirst}) and \texttt{green\_\allowbreak{}second\_\allowbreak{}closed} (\src{FullGreen}). The finite sums include directed bonds exactly as in the source energy definition; no independent factor of one-half is introduced. The negative sign matches the native spring convention. In particular, the prior quadratic energy combined with bilinear symmetry is essential to the derivation.

For all-site equations $Su=f$ and $Sv=h$, identity (\ref{eq:second}) implies finite stationary source reciprocity $\sum_i u_i h_i=\sum_i v_i f_i$. The imported closed spatial sum identity also implies $\sum_i f_i=0$ for an all-site equation on the complete finite lattice. This is a necessary mathematical neutrality condition on the prescribed stationary source data, not a claim about physical electric charge. It does not establish solvability for arbitrary sources without a boundary.

The mixed bond energy obeys a two-sided envelope from nonnegativity of $E(u+v)$ and $E(u-v)$:
\begin{equation}
 -(E(u)+E(v))\le2P(u,v)\le E(u)+E(v).
\end{equation}
The exact theorem \texttt{spring\_\allowbreak{}pairing\_\allowbreak{}energy\_\allowbreak{}envelope} in \src{MixedEnergyBounds} uses polarization and the same action-derived weights. This is a finite quadratic estimate, not a bound on an arbitrary nonlinear system's energy or physical stress tensor.
\newpage
\section{Finite-region Gauss balance and boundary terms}
For any finite region $R\subseteq X$ write $I_R$ for its indicator, equal to one on $R$ and zero off it. Applying the symmetry of $P$ gives the exact duality
\begin{equation}
 \sum_{i\in R}(Su)_i=P(I_R,u)=P(u,I_R)=\sum_i u_i(SI_R)_i.
 \label{eq:duality}
\end{equation}
Away from the crossing bonds the indicator has locally constant value, so its spring vanishes there. For each site define the total native weight of departing and entering directions by
\begin{align*}
 W_{\rm out}(i)&=\sum_{n:\ i+n\notin R}w_n,
 & W_{\rm in}(i)&=\sum_{n:\ i+n\in R}w_n.
\end{align*}
On $R$ the indicator spring is $-2W_{\rm out}(i)$, while off $R$ it is $2W_{\rm in}(i)$. Consequently the audited theorem \texttt{native\_\allowbreak{}c19\_\allowbreak{}gauss\_\allowbreak{}law} in \src{GaussLaw} gives
\begin{equation}
 \boxed{\sum_{i\in R}(Su)_i
  =-2\sum_{i\in R}u_iW_{\rm out}(i)
   +2\sum_{i\notin R}u_iW_{\rm in}(i).}
 \label{eq:gauss}
\end{equation}
This is a signed two-sided crossing-cut formula, with all weights and the native factor 2 retained. Empty and complete regions have zero cut response. The term ``Gauss balance'' denotes this finite source-versus-cut identity, not the electric divergence equation of Maxwell theory. If $Su=f$ on $R$, its left-hand side is the mathematical source sum $\sum_{i\in R} f_i$.

The generic oriented-network cut/divergence identity is established mathematics and has a verified formal predecessor in S\'ebastien Sergenton's theorem \texttt{Theorie.Reseaux.Network.cut\_\allowbreak{}flux\_\allowbreak{}eq\_\allowbreak{}sum\_\allowbreak{}divergence} \cite{sergenton}. For a signed edge flow it equates the signed cut sum with the sum of incidence divergence over the selected vertices; parallel edges retain their indices. We credit that independently formalized result as the generic cut/divergence precedent. The new owner proof specializes the structural idea to the weighted action-derived spring, using its indicator duality and native inverse-bond geometry. It does not claim discovery of the generic divergence theorem, nor directly import Sergenton's separate network implementation. The earlier source and its adapted LeanPool port have Apache 2.0 provenance, separate from the owner source license.

For two real profiles define the antisymmetric edge transfer
\[
 K_e(u,v)=w_e\bigl(u_{s(e)}v_{t(e)}-v_{s(e)}u_{t(e)}\bigr).
\]
Reversal and exchange of the profiles each change its sign. The audited \texttt{regional\_\allowbreak{}green\_\allowbreak{}second} theorem in \src{RegionalGreen} is
\begin{multline}
 \sum_{i\in R}\bigl[u_i(Sv)_i-v_i(Su)_i\bigr]\\
 =\sum_e \bigl(I_R(s(e))-I_R(t(e))\bigr)K_e(u,v).
 \label{eq:regional}
\end{multline}
Only crossing bonds contribute (\src{GreenCutSupport}); profile exchange or region complement reverses the sign, and selecting the full or empty region gives zero. For interior equations $Su=f,Sv=h$ on $R$ this proves the corresponding source identity with $u_ih_i-v_if_i$ on the left. Regional reciprocity follows only when this cut term is zero; no uncontrolled boundary flux is discarded.
\newpage
\section{Grounded reciprocity and finite Green representation}
Now assume $X$ nonempty and fix a boundary $B\subseteq X$ such that every site reaches $B$ via a finite native neighbor path. From the earlier finite Laplace theorem, every real source $f$ and boundary data have a unique finite Dirichlet solution on this reachable geometry. Define $R_Bf$ here as the unique real profile with
\begin{equation}
 S(R_Bf)_i=f_i\ (i\notin B),\qquad (R_Bf)_b=0\ (b\in B).
\end{equation}
Real source values on the boundary do not impose an extra interior equation. They are ignored by the grounded inverse. For sources $f,h$, applying (\ref{eq:second}) to the zero-boundary responses gives
\begin{equation}
 \boxed{\sum_i(R_Bf)_i h_i=\sum_i(R_Bh)_i f_i.}
 \label{eq:reciprocity}
\end{equation}
This follows because the boundary profile factor is zero in both pairings, irrespective of the unspecified boundary spring. The actual source reciprocity theorem is in \src{DirichletReciprocity}. Let $\delta_a(i)$ be the source equal to one at site $a$ and zero elsewhere; define the finite grounded point response by $G_B(a,b)=(R_B\delta_a)_b$. Using (\ref{eq:reciprocity}) for two point sources proves
\begin{equation}
                       G_B(a,b)=G_B(b,a).
\end{equation}
The theorem \texttt{point\_\allowbreak{}green\_\allowbreak{}symmetric} is in \src{PointGreen}. The Laplace source sign bound implies $G_B(a,b)\le0$ everywhere; for an interior source site $a\notin B$, $G_B(a,a)<0$ (\src{GreenKernelSigns}). A source on $B$ has zero grounded response, not a strictly negative diagonal. These signs reflect $S$ being negative semidefinite, not an empirical force law.

The grounded inverse is linear in the prescribed real source (\src{Superposition}). Every finite source decomposes into weighted point data, and the audited mathematical endpoint \texttt{grounded\_\allowbreak{}green\_\allowbreak{}representation} in \src{GreenRepresentation} is the exact finite formula
\begin{equation}
                \boxed{(R_Bf)_b=\sum_{a\in X}G_B(a,b)f_a.}
 \label{eq:green}
\end{equation}
Here point data are supplied as a mathematical source argument; they are not a proof of a localized matter particle, electric charge, a measured detector response or a physical Green function. Existence and uniqueness of $R_B$ require the stated reachable boundary, in contrast to the closed or arbitrary-region identities which need only the finite reversible geometry.

Combining (\ref{eq:first}) with zero boundary values gives the exact source-work identity
\begin{equation}
       \sum_i(R_Bf)_i h_i=-E(R_Bf,R_Bh).
\end{equation}
Thus its diagonal is $-E(R_Bf)\le0$. The kernel bilinear form obtained by substituting (\ref{eq:green}) is symmetric and negative semidefinite (\src{SourceEnergy}, \src{KernelForm}). It is not claimed to be negative definite for all site sources: in particular boundary data alone do not contribute. No limit of this finite matrix to a continuum inverse or outgoing kernel is established.
\newpage
\section{Dirichlet energy minimum and scope limits}
For any finite boundary set $B$, let $u$ be harmonic off $B$ and let $w$ vanish on $B$. The pairing $P(w,u)=0$ because each summand vanishes either by interior harmonicity or by the boundary perturbation. From the exact energy polarization,
\begin{equation}
 E(u+w)=E(u)+E(w)-2P(w,u)=E(u)+E(w).
\end{equation}
The compiled statement \texttt{harmonic\_\allowbreak{}dirichlet\_\allowbreak{}minimum} in \src{Variational} consequently gives the inequality
\begin{equation}
                          \boxed{E(u)\le E(u+w).}
\end{equation}
This is the finite energy minimum among profiles with the same boundary values. It proves the comparison inequality for a harmonic profile and all such perturbations. Under reachability, the prior Dirichlet theorem gives a unique \emph{harmonic extension}; we do not advertise a separately formalized unique-minimizer theorem beyond this inequality and the prior uniqueness result. This distinction is relevant if a disconnected component does not reach the boundary.

The contribution is the mathematical bridge from one unchanged action-derived native spring to the finite Green, cut and grounded response identities, using the earlier Helmholtz energy and Laplace boundary providers and acknowledging Sergenton's generic formal divergence precedent. The identities do not establish a general Maxwell equation, an Einstein or Newton gravitational field, physical charge, a localized matter particle, empirical validation or general nonlinear V3.7 dynamics. Every source, boundary, profile and region is mathematical data subject to the reported assumptions. No physical clock or ruler is supplied. Proving a continuum Green kernel would require independent convergence and control of geometry, boundary conditions, solutions and scaling. No such theorem is implied by the finite formulas here.
\section{Formal source, verification, and reproducibility}
The exact public owner proof source is \href{https://github.com/gpartin/LeanGreenIdentitiesDerivation/tree/3b3881b3649b217ec5f50583f0f8c5e85baa6932}{\texttt{3b3881b3}}. Its actual lock uses Lean 4.37.0, Mathlib \href{https://github.com/leanprover-community/mathlib4/tree/b19a33db3379b26e9dd8e640ee93c4f0548fca0a}{\texttt{b19a33db}}, C19Core \href{https://github.com/gpartin/C19Core/tree/8a93eee2bf11813d8aabc2bec2dac035f96df7a2}{\texttt{8a93eee2}}, Helmholtz \href{https://github.com/gpartin/LeanHelmholtzDerivation/tree/d3393ac7ce6f40937a678e7f375092872f39867c}{\texttt{d3393ac7}} and Laplace maximum principle \href{https://github.com/gpartin/LeanLaplaceMaximumPrinciple/tree/b7e1b167c2bc8a02d77a2ea032817710d4886324}{\texttt{b7e1b167}}. The direct owner main \href{https://github.com/gpartin/LeanGreenIdentitiesDerivation/actions/runs/53486127658}{verification run 53486127658} passed 7,931 build jobs, the public audit and tracked dependency preservation. The exact audit explicitly prints the axioms of three endpoints: regional Green second identity, native finite Gauss balance, and grounded Green representation. All list only standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}. The same audit checks the harmonic energy minimum declaration and other source endpoints. This is a sampled explicit endpoint audit, not a separate axiom print for every compiled theorem. The owner proof scope documents that unrelated private research directories blocked an earlier discovery preflight, and hosted verification was used; this limitation is not represented as successful exhaustive provider discovery.

The source file hyperlinks in the text identify the exact formal statements. No independent downstream acceptance or journal peer review is claimed in this paper; any later acceptance is distinct from the immutable owner proof.
\newpage
\section*{Reproduction, attribution, and license}
For independent review, the immutable source and its \href{https://github.com/gpartin/LeanGreenIdentitiesDerivation/blob/3b3881b3649b217ec5f50583f0f8c5e85baa6932/Audit.lean}{\texttt{Audit.lean}} may be inspected and built with the locked dependencies in a fresh environment. The hosted owner workflow uses the following exact proof entry point:
\begin{verbatim}
git clone https://github.com/gpartin/LeanGreenIdentitiesDerivation
cd LeanGreenIdentitiesDerivation
git checkout 3b3881b3649b217ec5f50583f0f8c5e85baa6932
lake build LeanGreenIdentitiesDerivation
lake env lean Audit.lean
\end{verbatim}

\textbf{Attribution.} S\'ebastien Sergenton's independently authored generic network cut-divergence theorem is acknowledged explicitly in the owner source's scope and red-team record. The paper's native cut identity is a weighted specialization built from the reciprocal action's operator and prior C19 provider results, not a claim to originate the generic network theorem. Its separately licensed source is cited at the immutable revision below. The proof code in this owner repository is MIT licensed; the Sergenton source and its adapted port have their own Apache 2.0 license. The manuscript does not alter these source licenses.

\textbf{AI assistance.} The author directed the research. ChatGPT and Codex assisted research, Lean proof development, verification and manuscript preparation. Formal kernel verification is distinct from validation of the model assumptions and from empirical or human peer review.

\textbf{Manuscript license.} Creative Commons Attribution--NonCommercial--NoDerivatives 4.0 International (CC BY-NC-ND 4.0). The software source licenses are separate as described above.
\paragraph{LeanPool acknowledgment and contributor provenance.} The author thanks the LeanPool maintainers and reviewers for formal-source review, integration and reproducibility checks. Formal verification concerns the mathematical statements under their stated hypotheses; it does not constitute journal peer review, experimental validation or endorsement of the physical model. The weighted Green bridge was accepted as an extension of the existing Laplace card, not a separate project card. The independently formalized generic network cut-divergence precedent of S. Sergenton remains separately credited above. The current accepted proof is \href{https://github.com/LeanPool/lean-pool/pull/1876}{LeanPool PR 1876}, merged 2027-01-03 (UTC), \href{https://github.com/LeanPool/lean-pool/commit/cbdca4d28aa88e798979bb1d97bbd46d5a401ac3}{immutable merge cbdca4d2}. This acknowledgment-only edition changes neither the mathematical statements nor the source pins of the earlier manuscript.

\end{document}